\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm,top=28mm,bottom=28mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{123E46}
\definecolor{link}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,
 pdftitle={Counting additions and comparisons at any finite factor},
 pdfauthor={William Bergamo},
 pdfsubject={Research preprint. Not peer reviewed.},
 pdfkeywords={additive complexity, support functions, ReLU networks, tropical circuits, rank condensers}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\field}[1]{\textbf{\color{ink}#1.}\enspace}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\small\sffamily\color{link} ASTRA PAPERS \quad / \quad 008 \quad / \quad RESEARCH PREPRINT\par}
  \vspace{4mm}
  {\LARGE\bfseries\color{ink} Counting additions and comparisons\\[1mm] at any finite factor\par}
  \vspace{3mm}
  {\large William Bergamo\par}
  {\small\itshape Independent Researcher\par}
  \vspace{2mm}
  {\small 18 December 2026\par}
\end{center}
\begin{abstract}
How many additions must a positive circuit use if it can multiply,
divide and reuse intermediate values for free? We give a binary family
with a fixed polynomial-time membership test for which approximating
the weighted sum within any finite factor over the positive orthant
requires $\Omega(N^{4/3}/\log^3 N)$ additions. On a fixed encoding of
satisfied three-literal formulas with their assignments we obtain
$N^{4/(1+\log_2 5)-\varepsilon}$ for every $\varepsilon>0$.
Both bounds count scalar rectifiers as well, even with arbitrary
signed affine operations and bounded uniform error for the support
function. For a tropical polynomial with two prices per bit, these
bounds also count minimum gates with unrestricted subtraction.
The proof removes entire blocks of shared gates. Its main
ingredient is a short system of measurements whose kernel has small
intersection with every space generated by a short, column-sparse
matrix. We give Lean proofs of both bounds, including the cost of the
Boolean construction used in the second.
\end{abstract}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\pr}{\operatorname{Pr}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\relu}{\operatorname{ReLU}}
\newcommand{\col}{\mathcal D}
\newcommand{\kk}{\mathbb K}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}
\newcommand{\dd}{\mathsf d}
\section{Two costs for the same family}

For a nonempty $F\subseteq\{0,1\}^N$ put
\[
  Z_F(X)=\sum_{y\in F}\prod_{i:y_i=1}X_i,\qquad
  h_F(w)=\max_{y\in F}\langle y,w\rangle .
\]
A positive circuit starts with variables and positive real constants.
Each binary addition costs one. Multiplication and division are free.
We ask for an output $T$ and a finite $K\ge1$ satisfying
\begin{equation}\label{factor}
 Z_F(X)/K\le T(X)\le K Z_F(X)\qquad(X\in(0,\infty)^N).
\end{equation}
The circuit and $K$ may depend on $N$. The same $K$ must work at
every input. There is no degree bound.

In the second model all signed affine operations of arbitrary finite
fan-in are free. We pay one per binary maximum or minimum, including
$\relu(u)=\max(0,u)$. An output $f$ must satisfy
\begin{equation}\label{error}
  |f(w)-h_F(w)|\le B\qquad(w\in\R^N)
\end{equation}
for some finite $B$. In both models intermediate values are reusable,
depth is unrestricted and we count a gate only once.
All logarithms in the paper have base two unless a ratio makes
the choice immaterial. We write $[n]=\{0,\ldots,n-1\}$.

\begin{theorem}[Table family]\label{main}
There is a sequence of nonempty binary families $F_N$, with
the membership test in Section~\ref{verifier}, such that for every
sufficiently large $N$ the cost $s$ in either model satisfies
\[
 N^4\le \big(2^{103}s\lfloor\log N\rfloor^3\big)^3.
\]
The test uses at most $1+6N+12N^2+20N^5$ scan ticks on logarithmic-size words.
For a three-literal CNF on $n$ variables with $c$ clauses, there is
a specified-bit instance of length $10(n+1024(c+1)^2)+2$ with a
completion in the family exactly when the formula is satisfiable.
\end{theorem}

\begin{theorem}[Flagged SAT]\label{sat}
Let $G_P$ consist of the all-zero word and the valid formula,
satisfying assignment and flag triples of Section~\ref{flag}. Write
$N=5P+1$. For each $\varepsilon>0$ and all sufficiently large $P$,
either cost for $G_P$ is at least
\[
  N^{\alpha-\varepsilon},\qquad
  \alpha=\frac{\log 256}{\log 100}=\frac4{1+\log 5}>1.204.
\]
\end{theorem}

The distinction between the two languages matters. In
Theorem~\ref{main} a table supplies the hard face. An independent field
provides the reduction from satisfiability. In Theorem~\ref{sat} the
formula itself enforces the measurements. We pay for the auxiliary
variables, clauses and binary indices needed to do so. The conclusion
concerns real circuits on weights. It gives no lower bound for Boolean
circuits deciding SAT and leaves P versus NP open.

\subsection{Context and proof plan}
Lower bounds for exact rational functions go back at least to
Kirkpatrick and Kedem~\cite{KK}. Here even the function computed by
the approximant is unspecified. Dividing by an intermediate sum is
permitted, a stronger operation than supplying individual reciprocals
at the inputs~\cite{JSS}. The subtraction-free literature illustrates
the effect of division~\cite{FGK}. Our earlier bound~\cite{six}
counts $\Omega(N\log N)$ additions on a different family. The new
family need not have its bounded-occurrence encoding.

Hertrich and Loho~\cite{HL} relate networks for support functions to
extended formulations. Black et al.~\cite{BHKL} obtain exponential
virtual extension complexity for some matroid base polytopes by
counting. That result allows a choice among many polytopes at each
length. Here a fixed verifier defines all the words. Exponential bounds
for tropical circuits with positive scalings~\cite{HS} leave open what
can be done with signed intermediate linear combinations. Recent upper
bounds from efficient optimization~\cite{KKT} use a stronger algorithmic
hypothesis than testing a proposed word.

Our first step is to choose successive directions of the objective.
The first direction that breaks a comparison lets us remove the
corresponding gate. A distance estimate already constrains how often
a comparison can change. To get a power above linear, we impose a
condition on whole spaces of changes. Section~\ref{blocks} turns
that condition into a lower bound. Sections~\ref{short} and~\ref{spread}
build short local measurements and arrange them in overlapping lists.
Section~\ref{verifier} fits the resulting test into the word. The last
part of the paper gives a less direct but smaller Boolean implementation
for Theorem~\ref{sat}.

\section{The first direction that resolves a comparison}\label{prices}
\subsection{Passing to a homogeneous computation}
For a positive wire $T$ consider $\log T(2^{tw})$ for $t\to+\infty$.
By induction it equals $t f(w)+O(1)$ for each fixed $w$. A variable
contributes $w_i$, a constant contributes zero, and products and
quotients add and subtract leading terms. At an addition use
\[
 0\le \log(A+B)-\max(\log A,\log B)\le1 .
\]
The final slope in~\eqref{factor} is $h_F(w)$ since the weighted sum
lies between its largest term and $\card F$ times that term.
For~\eqref{error} use $f(tw)/t$. Biases disappear and maxima and
minima commute with the limit. These transformations respect every
shared wire. The whole orthant and the whole price space in the
hypotheses are essential.

Write a homogeneous signed computation in chronological order as
\begin{equation}\label{normal}
 u_i(x)=W_i x+\sum_{j<i}c_{ij}z_j(x),\qquad z_i(x)=\relu(u_i(x)).
\end{equation}
The output is a linear combination of inputs and stored $z_j$.
This costs one rectifier per comparison since
$\max(a,b)=b+\relu(a-b)$ and $\min(a,b)=a+b-\max(a,b)$.
The expressions $W_i$ are row vectors. Expanding only free linear
operations leaves each $z_i$ stored once.

\begin{lemma}[Restriction]\label{restrict}
Let $d$ be a direction and let $E_d$ be the maximizers of $d$ on
a nonempty finite set $E$. A computation of $h_E$ with $s$ rectifiers
gives one of $h_{E_d}$ with at most
$s-\card{\{i:u_i(d)\ne0\}}$ rectifiers.
\end{lemma}
\begin{proof}
For each wire $v$ and each fixed $x$, eventually
$v(td+x)=t v(d)+v_d(x)$. This is an equality by induction.
The residual at a rectifier is its argument's residual when the
coefficient of $t$ is positive, zero when negative, and the rectifier
of the residual at a tie. The output residual is $h_{E_d}(x)$ because
there are finitely many strictly smaller slopes. All uses of a wire
take the same residual. The threshold may depend on $x$, while the
residual circuit depends only on $d$.
\end{proof}

We may iterate this operation. For binary words, fixing a nonempty
pattern of prescribed bits gives a face by assigning price $1$ to
prescribed ones, $-1$ to prescribed zeros and zero elsewhere.
A coordinate projection then costs nothing. For a list $p$ of
coordinates, substitute the price $\sum_{j:p(j)=i}x_j$ at $i$.
This works even for repeated entries. When we choose a sign on one
coordinate to retain its majority value, at least half the words
remain.

\subsection{What distance alone can detect}
The following finite estimate isolates a feature of ordered
comparisons. It also explains why the stronger hypothesis of the
next section concerns a span. It holds over any field.

\begin{proposition}[Tail of a causal system]\label{tail}
Let rows $U_i=W_i+\sum_{j<i}a_{ij}Z_j$ satisfy
$\supp Z_i\subseteq S_i=\supp U_i$. Suppose the space $C$ spanned
by the $W_i$ has minimum support size at least $D$ on nonzero
vectors. If $h$ sets $S_i$ have size greater than $t$, then
\[
           \dim C\le2h\quad\text{or}\quad D\le(h+1)t.
\]
\end{proposition}
\begin{proof}
Assume $(h+1)t<D$. Let $H$ be spanned by the $Z_i$ for the $h$
large sets. For $|A|<D$, the subspace of $C+H$ supported on $A$
has dimension at most $h$, by taking the quotient by $C$.
Track the union $A$ of the small sets encountered so far.
Outside $A$, the next $U_i$ agrees with $W_i+v$ for some $v\in H$.
Whenever a small set adds a new coordinate, this vector is supported
on the enlarged union and nonzero outside the old one. The dimension
of the supported subspace therefore increases by at least one.
There can be at most $h$ increases, since even at the first possible
$(h+1)$st the union would still have size below $D$.
On the final union every small-index $W_i$ belongs to the sum of
$H$ and the coordinate space on the union. Adding the $h$ other
$W_i$ and restricting to $C$, the same quotient argument bounds
$\dim C$ by $2h$.
\end{proof}

To obtain rows of this type, evaluate the gaps and their rectified
outputs on a separately chosen signed axis for each input, and
multiply each column by its chosen sign. Equation~\eqref{normal}
then gives the displayed causal system exactly.

\section{Paying for a block of shared gates}\label{blocks}
Let $\col\subseteq\R^m$ be a set of report directions. Put
$C(\col)=\{v:\langle v,d\rangle=0\text{ for all }d\in\col\}$.
Say $\col$ has property $\mathcal O(g,\ell,R)$ if
\begin{equation}\label{obs}
 \dim\big(C(\col)\cap\operatorname{rowspan} A\big)<R
\end{equation}
for every real matrix $A$ having $m$ columns, at most $2g$ rows
and at most $2\ell$ nonzeros per column. There is no restriction
on the support of an individual row. In particular the generators
of the row space may lie outside $C(\col)$.

\begin{theorem}[Block bound]\label{gate}
Let $E\subseteq\{0,1\}^m$ have at least $2^{u+R}$ elements.
Suppose each measurement in $\col$ is constant on $E$. Suppose $\ell,R>0$, $\ell R\le g$ and
$\mathcal O(g,\ell,R)$ holds. A homogeneous signed computation
of $h_E$ requires at least $\ell u$ comparisons.
\end{theorem}
\begin{proof}
Use strong induction on the number $s$ of rectifiers, simultaneously
for all $E,u$. We can assume $u>0$. If some $d\in\col$ resolves
any gate, Lemma~\ref{restrict} leaves all of $E$ and strictly fewer
gates. Apply induction. Thus $u_i(d)=0$ for every gate and report
direction. Equation~\eqref{normal} gives $W_i\in C(\col)$.

Take the first $\min(g,s)$ gates. A hit at $x$ means $u_i(x)\ne0$.
If both $e_j$ and $-e_j$ give at least $\ell$ hits in the block
for some $j$, retain a majority bit at $j$ and restrict in the
corresponding direction. We have lost at most one bit of cardinality
and removed at least $\ell$ gates, as required by induction.

Otherwise pick $\sigma_j\in\{-1,1\}$ with fewer than $\ell$ hits
at $\sigma_j e_j$. For each gate in the block use both rows
\[
  U_{ij}=\sigma_j u_i(\sigma_j e_j),\qquad
  Z_{ij}=\sigma_j z_i(\sigma_j e_j).
\]
Their stack has at most $2g$ rows and fewer than $2\ell$ nonzeros
per column. Each $W_i=U_i-\sum_{j<i}c_{ij}Z_j$ belongs to its
row span. By~\eqref{obs} all these input rows lie in a space $V$
of dimension $p<R$. Take $p$ coordinate columns $J$ detecting
$V$, meaning restriction to $J$ is injective there.

Fix majority bits successively on $J$, retaining a subset $E'$
of size at least $|E|/2^p$. Under each restriction, unresolved
gates in the prefix still use input rows in $V$. Indeed a resolved
gate is replaced by zero or its linear expression in the inputs and
the preceding residual outputs. Substitution takes linear combinations
within $V$. The suffix never grows. Once the bits are fixed,
all directions $e_j$, $j\in J$, preserve $E'$. The first remaining
prefix gate is linear. Either its row is zero and we delete it, or
some such $e_j$ resolves it. Repeating clears the entire prefix.

If $s<g$ this leaves a linear function equal to $h_{E'}$.
Every word in $E'$ must then be its coefficient vector, by testing
both signs of each coordinate. This contradicts $|E'|>1$.
Otherwise at least $g\ge\ell p$ gates were removed. For $p\ge u$
this suffices. For $p<u$ induction supplies the remaining
$\ell(u-p)$ gates. The induction decreases $s$ even when $p=0$.
\end{proof}

\begin{corollary}[Using reports]\label{face}
Suppose every binary table of $m$ bits has a report of at most
$B$ bits, with equality of reports implying agreement on $\col$.
For each attainable report, suppose its inverse image is the
projection of a face obtained by fixing bits in $F$. If
$B+R+u\le m$ and the remaining hypotheses of Theorem~\ref{gate}
hold, both costs for $F$ are at least $\ell u$.
\end{corollary}
\begin{proof}
Some report has at least $2^{m-B}$ preimages. Use the homogeneous
computation, pin that report's face, project, and apply the theorem.
\end{proof}

\section{Short measurements on a list}\label{short}
We first work on a list of $t$ coordinates. Fix positive integers
$k,b,a,g,\ell$ satisfying
\begin{equation}\label{localineq}
 t\ge17,\quad k\le t,\quad 4t\le bk,\quad ba\le t,\quad
 128g\le ba,\quad 128\ell t\le bak .
\end{equation}
Use two arrays $c,d$ of length $2bk+t$ with nonnegative integer
entries below $2t^{100}$. Set $s_\lambda=2k\lambda$ and
\begin{equation}\label{chirp}
 A_\lambda(i,j)=c_{s_\lambda+i}\,d_{s_\lambda+i+j}\,c_j
 \quad(\lambda\in[b],\ i\in[2k],\ j\in[t]).
\end{equation}
For each $\lambda$, combine the $2k$ rows into $a$ measurements
using an $a$ by $2k$ matrix $Y_\lambda$ over $[t^{100}]$.
The directions are the rows of $Y_\lambda A_\lambda$ for all
$\lambda$.

\begin{theorem}[Short local description]\label{shortThm}
There are arrays $c,d$ for which a uniform choice of the
$q_0=2kba$ entries of $Y$ fails $\mathcal O(g,\ell,k)$ with
probability at most $t^{-29q_0}$.
\end{theorem}

\subsection{Preserving aggregate rank}
We use the folded evaluation method of Guruswami and
Kopparty~\cite{GK} and Forbes and Guruswami~\cite{FG}. We need
one integer array that works simultaneously for every real subspace.

\begin{lemma}\label{fold}
The arrays in~\eqref{chirp} can be chosen so that every real
$k$-dimensional subspace $V\subseteq\R^t$ satisfies
\[
                 \sum_{\lambda<b}\dim A_\lambda V\ge bk-t .
\]
\end{lemma}
\begin{proof}
As $b,k\le t$, we have $2bk\le t^{100}$. Choose a prime
$t^{100}<p\le 2t^{100}$ and a generator $\gamma$ of the multiplicative
group modulo $p$. Take least residues for
$c_i=\gamma^{-\binom i2}$ and $d_i=\gamma^{\binom i2}$.
Modulo $p$ the entries become $\gamma^{(s_\lambda+i)j}$.
We first prove the bound over every extension of $\mathbb F_p$.

View a basis of $V$ as polynomials $f_j$ of degree less than $t$.
Elimination gives distinct leading degrees $e_j$.
Consider the $k$ by $k$ matrix
\[
      B(X)_{ji}=X^{t-e_j}f_j(\gamma^i X),\qquad i,j\in[k].
\]
The coefficient of $X^{kt}$ in its determinant is the product of
the leading coefficients times a Vandermonde determinant on
the distinct $\gamma^{e_j}$. Thus the determinant is nonzero
of degree at most $kt$. At $X=\gamma^{s_\lambda+v}$ for $v\in[k]$,
the matrix uses a window of $k$ rows within block $\lambda$, up
to transposition and nonzero row scalings. Its rank is at most
$r_\lambda=\dim A_\lambda V$. The determinant vanishes there
to order at least $k-r_\lambda$. To see this, make a constant
invertible column change with $k-r_\lambda$ columns in the
specialized kernel and factor out one linear term per such column.
These $bk$ evaluation points are distinct. Hence
$k\sum_\lambda(k-r_\lambda)\le kt$.

For transfer to $\R$, take a valuation ring $\mathcal V$ in $\R$
dominating $\Z_{(p)}$, using the valuation domination theorem.
Its residue field has characteristic $p$. For a real subspace $W$,
reduce $W\cap\mathcal V^t$ coordinatewise. The resulting space
has dimension $\dim W$. Indeed choose a nonzero vector, divide
by a coordinate that makes all entries integral in $\mathcal V$
(using total divisibility), and split off this pivot. Its pivot
coordinate is one, so the same direct split holds for integral
vectors and after reduction. Induct on dimension. For an integer
matrix $A$, applying its reduction to the reduced space gives
a subspace of the reduction of $AW$. Ranks can therefore only
decrease on passage to the residue field. Applying the bound there
to the same reduced $V$ in every block proves the lemma.
\end{proof}

\subsection{Two polynomial counts}
Here are the elementary counting bounds we will use. For $v$
variables, polynomials of total degree at most $D$ lie in a space
of dimension at most $(D+1)^v$ by counting monomials.
\begin{lemma}\label{patterns}
For $n$ polynomials of degree at most $D$ in $v$ variables the
number of distinct patterns of zeros is at most $(nD+1)^v$.
A rational map in $v$ parameters with $q$ outputs, a common
denominator and numerator and denominator degrees at most $D$,
hits at most $(q(p-1)D+1)^v$ points of a product grid with $p$
possible values in each coordinate, wherever it is defined.
\end{lemma}
\begin{proof}
For the first assertion take one representative point for each
pattern of nonzeros. Multiply the polynomials in that pattern.
Ordered by pattern size, evaluations on the representatives
give a triangular matrix with nonzero diagonal, since a product
can be nonzero only on a superset. This is the zero-pattern
argument of R\'onyai, Babai and Ganapathy~\cite{RBG}.
For the second assertion take a preimage of each attained grid
point. Compose its tensor product of univariate Lagrange indicators
with the map and clear the denominator to power $q(p-1)$.
Evaluations give a nonsingular diagonal matrix. Apply the
dimension bound in each case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{shortThm}]
Write $q=q_0$ temporarily. Failure gives $k$ independent vectors
in the kernel lying in a span as in~\eqref{obs}. Pad the generator
matrix to $2g$ rows. Record $2\ell$ slots per column with row
indices, allowing repetition and zero entries. There are at most
$(2g)^{2\ell t}$ patterns. The coefficients expressing the $k$
vectors and the entries in the slots give
$p_0=2gk+2\ell t$ real parameters. Each vector entry is quadratic
in them.

For fixed such vectors, the equations saying that all mixed rows
annihilate them are linear in the $q$ unknowns of $Y$. By
Lemma~\ref{fold} the rank is at least $a(bk-t)$, since each
mixed row has its own variables. Thus the nullity is at most
$u_0=q-a(bk-t)$. Choose at most $u_0$ coordinates that detect
this kernel. There are at most $2^q$ choices. Append equations
specifying those coordinates as additional parameters, padded
to $u_0$ if needed. The resulting system $MY=z$ has full column
rank. Solve using $M^\top M$ and $M^\top z$. Cramer's rule gives
a common denominator and degrees at most $4q$ since the entries
of $M$ have degree at most two. The determinant is nonzero at
the witness. This step avoids any need to count row pivots in
an arbitrarily tall matrix.

Lemma~\ref{patterns} bounds the number of bad grid points by
\[
 (2g)^{2\ell t} 2^q\big(4q^2(t^{100}-1)+1\big)^{p_0+u_0}.
\]
Indeed the parameter sets may be enlarged to all points where
the relevant denominators are nonzero. We have $q\le2t^2$,
$u_0\le5q/8$, $p_0\le q/64$ and hence $p_0+u_0\le2q/3$.
The prefactor is at most $t^q$ using $2g\le t$, $4\ell t\le q$
and $t\ge17$. The parenthesis is at most $t^{105}$.
Division by $t^{100q}$ gives the claimed probability.
\end{proof}

\section{Spreading a space across overlapping lists}\label{spread}
We now arrange $m=Mw$ coordinates in $M$ groups of $w$.
Each group receives an ordered $d$-tuple of labels from $[l]$,
with repetitions allowed. A label's list contains all positions of
the groups naming it, once each in increasing order. Pad to length
$t$ by repeating position zero. If a list overflows, keep the first
$t$ entries. We will choose labels so that no overflow occurs.

\begin{lemma}[Lists]\label{lists}
Let $R>2k$ and suppose all parameters are positive integers. Assume
\begin{align}
 2Md&\le lc,\qquad 16Md\le c^2,\qquad cw\le t,\label{capacity}\\
 h&\le M,\qquad 2hw\le\delta,\qquad 2MKR\le h2^d,\label{mass}\\
 8(2MKR+1)^{lR^2}2^M&\le K^h .\label{trace}
\end{align}
There is a labeling such that every subspace of $\R^m$ of dimension
at least $R$, with each nonzero vector supported on at least $\delta$
positions, has rank at least $k$ on some list.
\end{lemma}

\begin{proof}
First work in any real space of dimension $R$ with $l$ subspaces
$W_i$ of dimension at most $k$. Choose a subspace $H$ maximizing
\[
             2\sum_i\dim(W_i\cap H)-l\dim H .
\]
This integer score is bounded above and at least zero at the
maximum, so $\dim H\le2k$. Write $\bar W_i$ for the image of
$W_i$ in the quotient by $H$. Comparing the score with that for
the inverse image of any quotient subspace $U$ gives
\[
              \frac1l\sum_i\dim(\bar W_i\cap U)\le\frac{\dim U}2.
\]
Indeed the increment of each intersection dimension is
$\dim(\bar W_i\cap U)$. Call a tuple marked if the corresponding
$\bar W_i$ have nonzero common intersection. Drawing $d$ independent
labels and intersecting successively shows that the fraction of
marked tuples is at most $R/2^d$.

\field{Simultaneous control}
The subspaces will be selected after the lists. We need a single
sample that works for all their possible choices. Identify the
quotient with a complement of $H$ in $\R^R$. Each quotient image,
viewed in $\R^R$, is the kernel of an $R$ by $R$ matrix. For a
tuple, stack its matrices into $B$. The tuple is marked precisely
when $\det(B^\top B)=0$. These polynomials have degree at most
$2R$ in $lR^2$ variables, including when dimensions vary.

Draw $M$ independent primary tuples. We bound the probability
that some marking of density at most $h/(2MK)$ has at least $2h$
marked primaries. If that happens, choose one such marking and draw
an independent array of $M$ rows and $K$ columns of tuples. With
conditional probability at least $1/2$ the array has fewer than
$h$ marked entries by its expectation. Choose one column in each
row uniformly and swap that entry with the primary of the row.
For each fixed selector the swap is a bijection. The resulting array
is therefore still uniform and independent of the selector.

In at least $h$ rows the selected entry is now the only marked
one in that row. For a fixed resulting array, Lemma~\ref{patterns}
bounds the possible traces on its cells by $(2MKR+1)^{lR^2}$.
A trace and a choice of the forced rows determine at least $h$
selector values. The fraction of selectors is at most
$(2MKR+1)^{lR^2}2^M/K^h$. Doubling this bound and using~\eqref{trace}
gives failure probability at most $1/4$. The extra array plays the
role of the independent sample in uniform convergence arguments
such as~\cite{VC}.

\field{Capacity}
The sum over labels of the variances of the occurrence counts is
at most $Md$. The mean for each is $Md/l\le c/2$. Consequently
the probability of any count exceeding $c$ is at most $4Md/c^2
\le1/4$. Fix primary tuples satisfying both conclusions. Each list
uses at most $cw$ positions before padding.

\field{Recovering rank}
Take an $R$-dimensional subspace $V$ of the given space.
In $V^*$ let $W_i$ be the span of the coordinate functionals on
list $i$. If all their dimensions were below $k$, choose $H$ as
above. By~\eqref{mass} the marked density is at most $h/(2MK)$.
Choose $0\ne v\in V$ annihilated by $H$. Whenever $v_j\ne0$,
the $j$th coordinate functional lies outside $H$ and belongs to
each space named by its group. This marks the tuple of that group.
There are fewer than $2h$ marked groups, so
$|\supp v|<2hw\le\delta$, a contradiction.
\end{proof}

\subsection{Forcing distance with small buckets}
Arrange the $m=r^2$ positions in an $r$ by $r$ table. Choose
four maps from $[r]$ to $[q]$. In each row and each column,
measure the sum over every bucket of every map. The same four
maps are used throughout.

\begin{lemma}\label{hash}
For $r$ divisible by $2^{24}$ put $p=r/256$, $e=r/2^{24}$
and $q=r/128$. Maps exist with bucket sizes at most $256$
such that any nonzero real table with all these sums zero has
at least $e^2$ nonzero positions.
\end{lemma}
\begin{proof}
First draw four independent maps to $[p]$, each value uniform
and independent. For a set of $s\le e$ positive size, absence
of a singleton bucket implies that its image uses at most
$j=\lfloor s/2\rfloor$ buckets. A union bound over these sets
and their possible image covers gives at most
\[
 \binom rs\left[\binom pj (j/p)^s\right]^4
 \le (64rs/p^2)^s \le 4^{-s}.
\]
For the middle inequality use $\binom nk k^k\le(4n)^k$
and $\binom pj^2 j^{2s}\le(4p)^s s^s$, the latter by taking
out two factors of $j^j$ and using $2j\le s$. The sum is below
one. Split each bucket into pieces of size at most $256$.
This preserves singletons and uses at most $p+r/256=q$ buckets.
Any nonzero kernel vector on one axis must now have more than
$e$ nonzeros. A nonzero row meets that many nonzero columns
and each such column has more than $e$ nonzeros.
\end{proof}

\begin{proposition}[Assembly]\label{assembly}
Suppose Lemmas~\ref{lists} and~\ref{hash} hold with $\delta=e^2$.
Augment the axis measurements by a system satisfying
$\mathcal O(g,\ell,k)$ on each list. The resulting measurements
satisfy $\mathcal O(g,\ell,R)$.
\end{proposition}
\begin{proof}
If an intersection in~\eqref{obs} had dimension at least $R$,
the axis checks would give its minimum distance by Lemma~\ref{hash}.
One list would see at least $k$ dimensions. Restricting the
generators to this list simply copies their columns, even at
repeated coordinates. The restricted span still has the same
bounds on rows and nonzeros per column and contains that space
in the kernel of the local measurements, a contradiction.
\end{proof}

\section{The word and its verifier}\label{verifier}
\subsection{Integer scales}
Use an integer $L\ge 2^{51}$ and put $T=2^L$, $C=2^{30}$,
$n=2^{68}L^4T^2$ and $m=n^3$. The deliberately large threshold
makes the following simultaneous choices convenient. The results
are asymptotic.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Part & Parameters\\
\midrule
Table & $r=n^{3/2},\ q=r/128,\ e=r/2^{24},\ \delta=e^2$\\
Lists & $w=L^2,\ M=m/w,\ d=8L,\ l=16n/L$\\
Sampling & $c=n^2,\ t=cw,\ K=T,\ h=4M/L$\\
Local ranks & $k=n/(CL),\ R=3k$\\
Blocks & $b=4CnL^3,\ a=n/(4C^2L^3)$\\
Gate bound & $g=ba/128,\ \ell=bak/(128t),\ u=m/4$\\
Report width & $v=4096L$\\
\bottomrule
\end{tabular}
\end{center}
The parameter $K$ in the sampling row is the auxiliary sample size in
Lemma~\ref{lists}, independent of the approximation factor.
All entries are integers. In particular $bk=4t$, $ba=n^2/C$
and $\ell=2LT^2$. Thus~\eqref{localineq} and $\ell R\le g$
hold by substitution. For the latter, $3k^2\le t$ suffices.

Here are details on the simultaneous estimates. We use
$2^{256}L^{16}\le T$, valid already for $L\ge4096$ by induction
since $(4097/4096)^{16}\le2$. The mean condition in~\eqref{capacity}
is an equality and $16Md=128n^3/L\le n^4$. Also $2hw=8m/L\le
m/2^{48}$ and $2MKR\le h2^d$ follows from $3\cdot2^{37}L^4\le T$
and $2^d=T^8$. For~\eqref{trace}, $M\le T^7$, $2R\le T^3$,
$2MKR+1\le T^{12}$ and $12LlR^2\le M$ since $1728\le C^2$.
Thus its left side is at most $2^{3+2M}\le2^{4M}=K^h$.

\subsection{A fixed binary format}
For $N\ge128n(2^{51})^3$, with $n(L)$ as above, take the largest
$L$ for which $128n(L)^3\le N$. The word consists of the following
fields in order. Within the table and the fields below, use
lexicographic order of indices, last index varying fastest, and
least significant bit first for integers. The SAT field has its
own convention.
\begin{enumerate}
\item The $r$ by $r$ binary table.
\item A header containing $r$ quadruples of bucket numbers in
$[q]$ at $6L$ bits each, $M$ tuples of $d$ labels in $[l]$
at $3L$ bits each, the two arrays of~\eqref{chirp} at $512L$
bits per entry, and the $2kba$ entries of $Y$ at $512L$ bits
each, ordered by $(i,\lambda,\text{output row})$.
The same $Y$ is used on every list in this format.
\item The row sums followed by the column sums, ordered by axis
position, map and bucket, at nine bits each. Then the dense
reports ordered by label, block and output row, at $v$ bits each.
\item The independent SAT field on the remaining positions.
\end{enumerate}
For a header field of range $[z]$ decode modulo $z$ and require
the canonical re-encoding to match. For every header, compute the
reports using the lists of Section~\ref{spread} and take the stated
low bits. A word passes if its encoded fields match and its SAT
field passes. No distance, rank or optimality certificate is required.

The header fits because $q\le T^6$, $l\le T^3$, $t\le T^5$
and $2t^{100}\le T^{512}$. A dense report before truncation is
at most $t(2k)(2t^{100})^4<2^v$. On the good bucket maps of
Lemma~\ref{hash} every axis sum is at most $256$. The number of
report bits is
\begin{equation}\label{bits}
 B=2r(4q)9+lba\,v=(9/16+2^{-14})m.
\end{equation}
In particular $B+3k+u\le m$. The table, header and reports together
use
\[
 m+24rL+24M L^2+512L\big(2(2bk+t)+2kba\big)+B\le64m .
\]
For example $2bk+t=9t$, $2kba=2m/(C^2L)$, and
$9216Lt/m=9216L^3/n\le1$. At least half the word remains.
Below the threshold we use the whole word for the SAT field.

\subsection{A direct scan}
One may search $L$ only through $\lfloor\log N\rfloor$ and compare
the cutoff to $N$. If $\lfloor\log N\rfloor<2^{51}$, the small
branch applies immediately. All quantities used have $O(\log(N+2))$
bits, including the products and sums for noncanonical headers after
decoding. To compute a list slot, scan candidate positions and count
earlier positions whose group names the label. Take the candidate
of that rank, or the base position if absent. This handles duplicate
names, padding and overflow without arbitrary choices.

With all slots stored once, the three types of inner loops have
the following total index count
\begin{equation}\label{scan}
 lt\,m^2d+2r(4q)r+lbat(2k)\le10N^5 .
\end{equation}
The first term scans each candidate against all earlier positions
and their names. The second tests a cell against a bucket. The third
adds one term of a matrix report. Each inner step takes boundedly
many word operations with random access to the decoded fields.
The bound follows from $l,t,m,d,r,q,b,a,2k\le N$.
The counted verifier also scans the names of the candidate itself.
This at most doubles the slot term. Comparing the regenerated packet
takes at most $N$ further bit tests. Each header entry needed for a
test can be decoded from one logarithmic-size window. Computing the
scale and preparing the field offsets takes polynomial time.

\subsection{The formula convention}\label{flag}
For $P$ formula bits the length is $5P+1$. The first $P$ bits
describe a formula, the next $4P$ give the assignment and the
last bit is the flag. Accept the all-zero word. Otherwise require
flag one and the following successful parse. Write
$\nu(z)=\lceil\log(z+1)\rceil$. Formula integers are most
significant bit first.

The first two $\nu(P)$-bit integers specify a number of body bits
to skip and a number of consecutive clauses. Each clause contains
three literals. A literal has one sign bit (one for negation)
and a $\nu(4P)$-bit one-based index. Require a complete header,
a selected interval wholly in the body and every selected index
in $1,\ldots,4P$. Each clause must have at least one literal for
which the assignment bit differs from the sign bit. Repeated
literals are allowed. Other body bits and unused assignment
positions are unrestricted. This defines $G_P$.
For a tail of length $M'>0$ use $P=\lfloor(M'-1)/5\rfloor$
and require any remaining bits after the flag to be zero. The
empty tail is accepted.

For precision, count a tick for the innermost iteration of each
tabulation or test, with reductions streamed over its results.
The verifier can check the entire tail in at most $1+5N+12N^2$
ticks. Two scans check the zero case and padding. Reject an invalid
interval before reading clauses. Otherwise the clause count is at
most $P$. The checker validates three indices per clause and may
even scan all $4P$ assignment positions for each literal.
Thus the combined scan, including the table when present, takes at
most $1+6N+12N^2+20N^5$ ticks. This is a conservative bound for
a specific verifier. With word access the work per inner iteration
is bounded. A sequential implementation using school arithmetic
and polynomial-time scans for memory access gives polynomial bit
time as well.

\begin{lemma}[Pinning a formula]\label{pin}
Put $D(P,c)=2\nu(P)+3c(1+\nu(4P))$. If $n\le4P$ and
$D(P,c)\le P$, any formula of $c$ three-literal clauses on $n$
variables can be pinned in $G_P$, with projection to the first
$n$ assignment positions exactly its satisfying assignments.
\end{lemma}
\begin{proof}
Set skip zero, write the clause count and literals, pad with
zeros and fix the flag to one. The count fits because the length
bound implies $c\le P$. The parser tests exactly the stated
clauses and any satisfying assignment extends by zeros. The flag
excludes the exceptional all-zero word.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Choose the good bucket maps and labeling. Choose one good mixing
matrix system from Theorem~\ref{shortThm} and reuse it on every
list. Fix the header. Every table is possible with its correct
report and the zero tail. Fixing an attainable report and projecting
to the table therefore gives precisely its inverse image.
Proposition~\ref{assembly},~\eqref{bits} and Corollary~\ref{face}
give $s\ge\ell u$. Consecutive cutoffs have ratio at most $2^{18}$
since $n(L+1)/n(L)\le64$. Hence $N<2^{25}n^3$,
$L\le\lfloor\log N\rfloor$ and $n^4=2^{69}\ell u L^3$.
Cubing after substitution gives the asserted integer inequality.

For the specified-bit instance, now use $n$ for the number of
variables. Choose $N=10(n+1024(c+1)^2)+2$. The tail length is
at least $N/2$, so $P\ge n+1024(c+1)^2$. The inequality
$\nu(z)^2\le4z$ follows from $(j+1)^2\le4\cdot2^j$ with
$j=\lfloor\log z\rfloor$ for $z>0$. Thus
$1+\nu(P)+\nu(4P)\le8\sqrt P$ and
$D(P,c)\le32(c+1)\sqrt P\le P$. Use Lemma~\ref{pin} on the tail.
The table imposes no further condition on that tail. In particular
there is always a valid table part, by taking a zero table, a
canonical header and its computed reports.
\end{proof}

Under the usual explicit input convention (one wildcard or bit
per position, variables numbered consecutively), membership of
the completion problem in NP follows by guessing the word and
running the test. The pin positions and values above are writable
in polynomial time. Together with the standard NP-completeness
of three-literal SAT~\cite{CL}, this gives NP-completeness of
completion. The reduction and the scan bounds are the ingredients
specific to this construction.

\section{Encoding a small test inside SAT}\label{compile}
For Theorem~\ref{sat} we can choose a formula separately at each
length. Its constants may depend on the face. The size of an
explicit description of every coefficient is no longer the right
cost. We must bound the length of a formula that tests the chosen
report. We retain the lists and the two arrays, but now allow
\emph{different} mixing coefficients on different lists. They will
be taken from a common bank.

\subsection{Certificates and bit arithmetic}
For Boolean inputs indexed by $I$, regard a wire as its Boolean
function on the input. A certificate of cost $z$ is a set of at
most $z$ clauses, each with three possibly repeated literals on
wires. Every true evaluation must satisfy the clauses. Every
satisfying valuation agreeing on the required input wires must
agree on the stated output wires. These two conditions compose by
taking unions, both in parallel and in succession.

After pinning each output by one repeated-literal clause, let $z'$
be the resulting number of clauses. The first $|I|$ variables may
be reserved for the inputs, which are distinct functions. Give all
other mentioned wires distinct subsequent indices. At most $3z'$
additional positions are needed. Identifying equal Boolean functions
is harmless because true evaluations remain consistent and every
satisfying assignment still forces the required output. This is
an existence argument for a finite formula. No algorithm to decide
wire equivalence is needed. By Lemma~\ref{pin} it suffices that
\begin{equation}\label{fit}
        |I|+3z'\le4P,\qquad D(P,z')\le P.
\end{equation}
The projected assignments are exactly the inputs giving those
outputs. In particular every intended input has an extension.

A two-input Boolean gate needs at most four clauses by forbidding
each bad truth-table row. An arbitrary three-input gate can select
between two two-input gates, using five binary gates in all. A
$W$-bit sum modulo $2^W$ has cost at most $1+40W$ by computing
the sum and carry at each position and fixing the incoming zero.
A multiplication by a fixed integer followed by an addition costs
at most
\[
        U(W)=W+2W(1+40W)+(1+40W).
\]
Use the low $W$ bits of the multiplier, a zero word and $W$
doublings and conditional additions. This is valid for negative
constants too, since replacing a quantity by a congruent one
preserves the low bits under both operations. Intermediate
magnitudes need no bound. We will prove an ordinary integer range
bound for the final reports.

\subsection{A common tensor calculation}
Let $A_{iz},B_{yi},C_{ij}$ be fixed integer matrices with all
index sizes at most $\rho$. Given fixed constants $H_{\mathbf j}$
on strings of length $D$, consider the matrix with entries
\begin{equation}\label{tensor}
 K_{\mathbf y,\mathbf z}=\sum_{\mathbf j}H_{\mathbf j}
  \prod_{\nu=1}^D\left(\sum_i B_{y_\nu i}C_{ij_\nu}A_{iz_\nu}\right).
\end{equation}
For an input vector the transformation is $A^{\otimes D}$, then
a diagonal multiplication by the fixed vector $C^{\otimes D}H$,
then $B^{\otimes D}$. This follows by expanding the finite sums.
The diagonal need only be specified through the low bits of its
entries. Apply each tensor power one coordinate at a time. At each
stage there are at most $\rho^D$ outputs, each a sum of at most
$\rho$ fixed multiples. With $W$-bit inputs a sufficient clause
budget is
\begin{equation}\label{tensorcost}
   Q(D,\rho,W)=(2D+1)\rho^D\big(W+\rho U(W)\big).
\end{equation}
Injecting inputs into selected positions and filling the others with
a common zero word costs at most $W$ more. One may read any subset
of outputs. The two uses below differ in the identity inside the
parentheses of~\eqref{tensor}.

\subsection{The folded part by integer interpolation}\label{hankel}
Take $L=100r_0$, $D=51r_0$ and base $G=256$.
We need the matrix $d_{i+j}$ with $0\le i<2bk$, $0\le j<t$.
Both index ranges fit into $G^D$ since
\[
       2bk=8t=2^{139}L^{10}T^4\le 2^{r_0}T^4\le G^D
\]
for the scales in question. Write each index in $D$ base-$G$ digits.
For a string $\mathbf z$ over $[2G]$ use the fixed value
$d_{\sum_\nu z_\nu G^\nu}$, taking out-of-range values as zero.
This rule accepts digits larger than $G-1$. It therefore handles
the ordinary integer sum without any separate carry operation.

Let $V_{ju}=u^j$ for $j,u\in[2G]$, with $0^0=1$, and put
$\Delta=(\det V)^2>0$. Use $A_{ux}=u^x$, $B_{yu}=u^y$
for $x,y<G$ and $C=(\det V)\operatorname{adj}V$. Then
\[
          \sum_u u^{x+y}C_{uz}
           =\Delta\,{\bf1}_{z=x+y}.
\]
Thus~\eqref{tensor} computes the required Hankel operation times
$\Delta^D$. The factors $c_j$ before and $c_i$ after the operation
give~\eqref{chirp} times that same scalar. This is an integer
version of the evaluation and interpolation used in bilinear
convolution algorithms~\cite{JS}. Crucially,
$512^{51r_0}\le25^L$ by $512^{51}\le25^{100}$.

\subsection{The mixed part by five products}\label{five}
Set $j_0=L+40+4\nu(L)$, $D'=2j_0$. We use an alphabet consisting
of a bottom symbol $\bot$ and four leaves numbered $0$ through $3$.
For $i$ in this alphabet put
$A_{ix}={\bf1}_{x=\bot\text{ or }x=i}$ and $B=A^\top$.
For leaves $z$, let $C_{iz}={\bf1}_{i=z}-{\bf1}_{i=\bot}$.
The one-coordinate factor in~\eqref{tensor} is
\begin{equation}\label{leaf}
 {\bf1}_{x\in\{\bot,z\}}{\bf1}_{y\in\{\bot,z\}}-
 {\bf1}_{x=\bot}{\bf1}_{y=\bot}.
\end{equation}
It vanishes on a bottom-bottom pair and selects one leaf when
exactly one symbol is bottom. This five-product rule is a
zeta transform and inversion on the four-leaf poset.
Related transformations appear in~\cite{BHK,KKW}.

Give each label $\lambda$ a distinct subset $S_\lambda$ of
$j_0$ positions among $D'$. In one fixed block encode its $2k$
input indices by distinct leaf strings on $S_\lambda$ with
bottom elsewhere. Encode its $a$ output indices on the complement
with bottom elsewhere. There is room, since
\[
  4^{j_0}\ge2^{80}L^8 T^2,\qquad
  \binom{2j_0}{j_0}\ge 4^{j_0}/(2j_0+1)\ge l,
  \qquad 2k,a\le4^{j_0}.
\]
Here $j_0\le6L$ for our scales. Input locations are distinct
across labels as well. If the output and input labels differ,
some position belongs to the output label's subset and lies
outside the input label's subset. Both symbols there are bottom,
so the entire coefficient vanishes. For a common label exactly
one address survives. It is the string of leaves obtained by
combining the two encodings, and is injective in the pair of
indices for that label.

\begin{lemma}[One bank suffices]\label{bank}
There are fixed arrays $H$ indexed by block and leaf address
such that every label's mixture satisfies $\mathcal O(g,\ell,k)$.
All labels can be processed together for each block at cost
$W+Q(D',5,W)$ for that block.
\end{lemma}
\begin{proof}
Use independent uniform values in $[t^{100}]$ at each bank
location. For any one label the $2kba$ accessed locations are
distinct and its joint distribution is uniform on the full grid.
Locations may be shared between labels. By Theorem~\ref{shortThm}
the probability of any failure is at most
$l t^{-29(2kba)}<1$ since $l\le t$. Fix a successful bank.
The preceding computation of~\eqref{leaf} shows that~\eqref{tensor}
returns exactly the desired mixtures for all labels with no
cross terms. Apply~\eqref{tensorcost}.
\end{proof}

\subsection{The complete bit budget}
Fix a positive integer $C_0$ with $\Delta\le2^{C_0}$ and
use $W=(4096+C_0)L$. The unscaled dense reports lie below
$2^{4096L}$ and $D\le L$, so the scaled reports lie below
$2^W$. Scaling by a positive integer is injective. The axis
sums fit in nine bits and are left unscaled. Thus the output
bits determine the original reports even though all operations
were performed modulo $2^W$. The cardinality estimate uses the
\emph{original} $B$ of~\eqref{bits}. The clause count pays for
every bit actually compared.

For clarity, put $U=U(W)$, $Q_1=Q(D,512,W)$,
$Q_2=Q(D',5,W)$ and $A_0=2r(4q)$. A sufficient bound $z$ for
the clauses including the fixed output is
\begin{align}
 z={}&A_0(2W+256U) \notag\\
   &+l\big(t(W+U)+W+Q_1+2bkU\big)\notag\\
   &+b(W+Q_2)+(A_0+bla)W .\label{budget}
\end{align}
The first term sums at most $256$ table entries per bucket.
The second term handles input words, both diagonal scalings and
one folded transform per list. The third term uses one packed
transform per block. The last term pins each output bit.

Let $H_0=(2^{220}+C_0+4096)L^{20}$. Then
$5^{2j_0}\le 2^{220} L^{20}25^L$ since $2^{\nu(L)}\le2L$.
Each $Q_i$ is at most $H_0^8 25^L$ by~\eqref{tensorcost},
using $U\le H_0^3$, $W,D,D'\le H_0$ and $\rho\le512$.
Also $r,q\le H_0 T^3$, $l,b,k,a\le H_0 T^2$ and $t\le H_0 T^4$.
Using these bounds in~\eqref{budget} and $T^4\le25^L$ gives
\begin{equation}\label{expcost}
 1+m+z\le4096 H_0^9 T^2 25^L
       = A L^{180}100^L,\qquad A=4096(2^{220}+C_0+4096)^9 .
\end{equation}
In contrast, the gate bound is
$\ell u=2^{203}L^{13}T^8\ge256^L$.

\begin{proof}[Proof of Theorem~\ref{sat}]
Write $N=5P+1$ and $\gamma=\max(0,\alpha-\varepsilon)$.
Choose $\eta>0$ with $\gamma(\log100+\eta)<\log256$, and put
\[
        L=100\left\lfloor\frac{\log N}{100(\log100+\eta)}
                   \right\rfloor .
\]
This choice tends to infinity and satisfies
$2^{L(\log100+\eta)}\le N<2^{(L+100)(\log100+\eta)}$.
Consequently $N^\gamma\le256^L$ for every sufficiently large
$P$. Both index widths $\nu(P),\nu(4P)$ are bounded by $B_0L$
for a fixed integer $B_0\ge1$. By~\eqref{expcost} and the
exponential slack $2^{\eta L}$, eventually
$64B_0L(1+m+z)\le5P+1$. This implies~\eqref{fit} for
$|I|=m$, since $D(P,z)\le6B_0L(1+m+z)$.

Use the balanced lists and maps above and the bank of
Lemma~\ref{bank}. For any attainable report the resulting
formula forces exactly its table preimages after projection,
by the certificate argument. This is a face of the original
flagged language with the formula and flag pinned, projected to
the initial table variables of the assignment. Apply
Proposition~\ref{assembly} and Corollary~\ref{face}.
We get $s\ge\ell u\ge N^\gamma$ for every such length.
Finally $256^{250}>100^{301}$ proves $\alpha>301/250$.
\end{proof}

\section{Minimum gates with unrestricted subtraction}\label{tropical}
Problem~6 of Jukna, Seiwert and Sergeev~\cite[p.~16]{JSS} asks for a
nontrivial size lower bound for $(\min,+,-)$ circuits. The authors
exclude bounds explained by a very large degree. We give two examples
of degree half the input dimension. The point here is that a fixed
polynomial-time test recognizes the monomials at every length.
An earlier result already implies an existential answer, as explained
below.

Give bit $i$ two nonnegative prices, $a_i$ for one and $b_i$ for zero.
For a nonempty binary family $F$ define
\begin{equation}\label{paired}
 Q_F(a,b)=\min_{y\in F}\left(\sum_{i:y_i=1}a_i+
                                   \sum_{i:y_i=0}b_i\right).
\end{equation}
This is a homogeneous squarefree tropical polynomial of degree $N$
on $2N$ variables. A proposed monomial must use exactly one variable
from each pair, each with exponent one. Reading the choices recovers
the word to test. The additional work on a binary incidence vector
is a linear scan. Computing the sums and taking their minimum also
gives a finite circuit for every such $F$.

\begin{corollary}[Paired prices]\label{minbound}
Suppose a circuit with binary minimum, addition and subtraction
computes~\eqref{paired} on the nonnegative orthant. Allow arbitrary
real constants, signed intermediate values, unrestricted depth and
reuse. Let $m$ count minimum gates and $s$ count all non-input gates.
For $F=F_N$ of Theorem~\ref{main} and all sufficiently large $N$,
\[
 N^4\le \big(2^{103}m\lfloor\log N\rfloor^3\big)^3,\qquad m\le s.
\]
In particular $m$ eventually exceeds every constant multiple of $2N$.
For $F=G_P$ of Theorem~\ref{sat}, $N=5P+1$, every $\varepsilon>0$
and all sufficiently large $P$,
\[
 N^{\alpha-\varepsilon}\le m\le s.
\]
\end{corollary}

\begin{proof}
For any real objective $w$ and any $v$ with $v_i\ge\max(0,w_i)$,
\[
 Q_F(v-w,v)=\sum_i v_i-h_F(w).
\]
Using $v_i=\max(0,w_i)$ directly would cost $N$ extra comparisons.
To keep the count exact, set $v_i=t$ for every $i$ and examine each
wire for large $t$. For each fixed $w$ the prices are then positive.

Process the circuit in topological order. Each wire eventually equals
$c t-u(w)$, where $c$ is fixed independently of $w$ and $u$ is a
wire in a signed computation. The threshold may depend on $w$.
For $a_i,b_i$ the respective pairs $(c,u)$ are $(1,w_i),(1,0)$.
A constant $k$ gives $(0,-k)$. Addition and subtraction act
componentwise. At a minimum, the smaller slope wins eventually if
the slopes differ. With equal slopes take the maximum of the two
residuals. Either choice costs at most one comparison, and we may
use $\max(u,u)$ to count exactly one in the unequal case. The slope
test involves only circuit data. Previously computed residuals remain
available to every successor.

The output equals both $ct-u(w)$ and $Nt-h_F(w)$ for every
sufficiently large $t$. Evaluating at two such shifts forces $c=N$
and $u(w)=h_F(w)$. The same signed circuit works for every real $w$.
Apply Theorems~\ref{main} and~\ref{sat} with zero error.
\end{proof}

\noindent\field{Relation to earlier bounds}
Black, Hertrich, Kober and Loho~\cite[Corollary~1.5]{BHKL} prove an
exponential network lower bound for the maximum-weight basis value
of almost every matroid. Take $F$ to be the incidence vectors of its
bases. The direct substitution above already suffices. Each minimum
uses one rectifier via $\min(r,q)=r-\relu(r-q)$, and all linear
wires can be absorbed into affine expressions. Thus an exponential
bound survives the $N$ extra rectifiers. Their result therefore already implies an existential
answer to Problem~6. The counting argument supplies no uniform
membership algorithm for a hard sequence. Our earlier signed bound~\cite[Theorem~1.1]{six}
likewise transfers to an $\Omega(N\log N)$ minimum-gate bound for
a different, efficiently testable family. Corollary~\ref{minbound}
gives the larger exponents above for the two specified languages.
It does not settle the tropical permanent question in
\cite[Problem~4]{JSS}.

\section{Verification and scope}
The formal development uses Lean 4.19.0 and a pinned revision of
mathlib. The entry point \lean{Study008.lean} prints axiom
dependencies. In namespace \lean{Astra.Study}, the statements
\lean{addition_bound} and \lean{signed_bound} prove Theorem~\ref{main}'s
integer inequality. The theorem \lean{encoded_sat} proves both bounds
of Theorem~\ref{sat} with a common threshold. The separate
\lean{alpha_identity} and \lean{alpha_lower} check the exponent.
The file \lean{Audit.lean} identifies the two target functions
with their finite sum and finite maximum descriptions and gives
exact signed corollaries.

For Corollary~\ref{minbound}, \lean{Paired.lean} proves the degree,
arity and monomial tests. The proof in \lean{Tropical.lean} preserves
the comparison count. Its two applications are \lean{table_bound}
and \lean{flagged_bound}. The theorem \lean{superlinear} compares
the cost directly to the number of inputs.

The bit layout, array widths, formula parser, projected satisfying
sets and reduction are formalized. The theorem \lean{uniform_test} checks the direct membership
criterion and the combined scan bound, including the parser on
malformed inputs. The ordinary interpretation of the loop bodies
as word operations, their simulation on a bit machine and the
standard complexity classification of three-literal SAT are
background for the complexity discussion. No machine simulation
or formal Cook--Levin theorem is used in the gate bounds.

The good headers and the good formulas are existential. Neither
the verifier nor the reductions need to find them efficiently.
The proofs rely on uniform error over an unbounded price domain.
They say nothing comparable about approximation on a fixed bounded
box. The two exponents apply to the particular languages specified
here.

\subsection{Which part of the argument is specific to these bounds?}
The relevant linear algebra condition is~\eqref{obs}. In a linear
data structure the stored cells can be linear forms and a query can
read a sparse selection of them. Matrix rigidity and sparse
factorization give useful comparisons~\cite{DGW,KV}. Our order of
quantifiers is important. We fix the reports before seeing the
circuit, and the sparse generators may depend on the face, the
circuit and all earlier restrictions. A large minimum distance alone
does not exclude a long vector formed by adding many singletons.
We need the bound on the dimension of an entire intersection.

The short local description and the common bank address different
costs. Repeating one system on all lists keeps a header short.
Allowing different systems with correlated entries makes the
formula test small. The latter step works because the failure estimate
in Theorem~\ref{shortThm} is quantitative. A bare existence statement
for a single local system would not justify that step.

\field{Contributions}
William Bergamo set the research direction, developed the prompts
that framed the problem and its proof requirements, and steered
the investigation and the choice of results. OpenAI Astra assisted
with the mathematical arguments, literature review, writing,
formalization and finite checks. This is a research preprint
and has not been peer reviewed.

\end{document}